\documentclass[12pt]{article}
\usepackage[letterpaper,textwidth=5.84in,textheight=8.12in,top=1.38in,headheight=16pt,headsep=22pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{18314B}
\definecolor{accent}{HTML}{1F6555}
\usepackage[linkcolor=accent,citecolor=accent,urlcolor=accent,colorlinks=true]{hyperref}
\hypersetup{pdftitle={Two teams of equal weight},pdfauthor={Jaden Wong},pdfsubject={Exchange distances and local counts for balanced partitions}}
\newtheorem{thm}{Theorem}[section]

\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newcommand{\lead}[1]{\par\medskip\noindent\textcolor{accent}{\textbf{#1}}\enspace}

\newcommand{\floor}[1]{\left\lfloor#1\right\rfloor}

\renewcommand{\arraystretch}{1.1}
\selectfont
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\small\scshape Additive combinatorics}\par
\vspace{.8em}
\noindent{\color{ink}\huge\bfseries Two teams of equal weight\par}
\vspace{.55em}
\noindent{\Large Exchange distances and local counts for balanced partitions\par}
\vspace{.9em}
\noindent Contributed by Jaden Wong \hfill {\small MSC 2020 \enspace 05A17}\par
\vspace{.6em}
{\color{accent}\hrule height 1pt}

\begin{abstract}
Divide the weights one through $4m$ between two named teams of equal cardinality and sum. Starting with a fixed balanced team, how many balanced outcomes require exactly $r$ replacements? We compare a team containing the extreme weights with one taking alternating complementary pairs. Exact formulas for the first nontrivial exchange counts have different cubic leading coefficients. For exchanges of arbitrary size we compute both the number of outcomes and the support of the weight transferred. The tables cover team sizes sixteen through thirty.
\end{abstract}
\section{Balance relative to a starting assignment}
Take $4m$ people with distinct integer weights $1,\ldots,4m$. Each team takes $2m$ people of total weight $m(4m+1)$. Fix a possible first team $A$ and write $B$ for its complement. For another feasible first team $C$, define
\[
 R_A(C)=|A\setminus C|,\quad
 F_A(r)=\#\{C:R_A(C)=r\}.
\]
An exchange of size $r$ is simultaneous. Requiring balance after every individual swap would forbid any movement because the weights are distinct. We count the final assignments, ignoring the order in which the people move.

For comparison, the subset sum exercise described by Vonk \cite{vonk} counts equal sums for an initial interval with unnamed sides. Here the size constraint is imposed throughout and the names of the teams matter. We focus on how the choice of initial assignment changes the local count, even when the global number of possibilities is unchanged.

Replace weight $x$ by $2x-(4m+1)$. The resulting coordinates are the signed odd numbers of magnitudes one through $4m-1$. Balanced teams of the correct size now have sum zero. Write $P_j$ for the pair of coordinates $\pm(2j+1)$ for $0\le j<2m$. Our two choices are
\[
 A_O=\bigcup_{j=m}^{2m-1}P_j,\qquad
 A_E=\bigcup_{j=0}^{m-1}P_{2j}.
\]
The outer choice groups the smallest and largest weights together. The alternating choice takes every second pair in increasing order of magnitude.

\section{The local counts}
Write $h_s$ for the number of pairs $0\le i<j<m$ with $i+j=s$, extended by zero to all other indices. For either team a single replacement is impossible and there is exactly one outcome at distance zero.
\begin{thm}
The two-replacement counts are
\begin{align*}
 F_{A_O}(2)&=m^2+2\sum_{d=1}^{m-1}(m-d)
                (m-d+\floor{d/2}),\\
 F_{A_E}(2)&=m^2+2\sum_{d=1}^{m-1}(m-d)^2
                  +2\sum_s h_s h_{s-1}.
\end{align*}
\end{thm}
\begin{proof}
A pair leaving the first team must have the same sum as the pair entering. Zero sums give $m$ choices on each side. Negative sums contribute as much as positive sums by negation.

For the outer team a positive sum of two positive entries exceeds every sum available in the inner team. A positive sum involving opposite signs equals $2d$ with $1\le d<m$, and there are $m-d$ such choices. The inner team realizes this sum in $m-d$ ways with opposite signs. With both entries positive we need $i+j=d-1$, $0\le i<j<m$, giving another $\floor{d/2}$ choices.

For the alternating team the two lists of magnitudes are $4i+1$ and $4i+3$ for $0\le i<m$. Opposite signs give multiples of four, with multiplicity $m-d$ at $4d$ on each side. Two positive signs give sums congruent to two modulo four. Equality between the two teams requires $4s+2=4t+6$, or $t=s-1$. Multiplying multiplicities and summing proves the claim.
\end{proof}
\begin{cor}
As $m$ increases the two counts satisfy
\[
 F_{A_O}(2)=\tfrac56m^3+O(m^2),\qquad
 F_{A_E}(2)=m^3+O(m^2).
\]
\end{cor}
\begin{proof}
The common square sum contributes $\tfrac23m^3+O(m^2)$. In the outer correction replacing $\floor{d/2}$ by $d/2$ costs $O(m^2)$ in total, leaving $\sum_d d(m-d)=(m^3-m)/6$. For the alternating correction, on $0\le s\le 2m-2$ the number of ordered pairs allowing equality is $\min(s+1,2m-1-s)$. Removing the diagonal and halving gives $h_s$ within one of half this tent function. The adjacent term $h_{s-1}$ has the same approximation within two. Consequently twice the sum of products equals half the sum of the squared tent heights up to $O(m^2)$. Each height below $m$ occurs twice, and the peak once. This gives $m^3/3+O(m^2)$.
\end{proof}
Thus for large teams the alternating reference has about a fifth more outcomes at distance two. This comparison concerns counts at a particular distance. The total number of assignments is independent of the starting team.

\section{Exchanges of arbitrary size}
Return to the original positive weights. For a finite weight set $S$ let $f_S(r,t)$ count $r$-subsets of sum $t$. Then
\[
 F_A(r)=\sum_t f_A(r,t) f_B(r,t).
\]
Indeed the pair $(A\setminus C,C\setminus A)$ determines the final team uniquely. Conversely any such pair of equal cardinality and sum gives a balanced outcome. This bijection also identifies the possible transferred totals with the intersection of the supports of the two arrays.

To compute an array start with $f(0,0)=1$ and zeros elsewhere. For each new weight $w$ add $f(r-1,t-w)$ into $f(r,t)$ in decreasing order of $r$. Subsets using the new element are counted exactly by the added term. Decreasing order prevents reuse. The arrays have $O(m^3)$ possible cells since cardinalities are linear and sums quadratic in $m$. The computation uses $O(m^4)$ integer additions per reference before taking the inner products.

Complementation $C\mapsto C^c$ interchanges distances $r$ and $2m-r$. It replaces the common exchanged total $t$ by $m(4m+1)-t$. Therefore the absolute centered deviation
\[
 \left|2t-r(4m+1)\right|
\]
is preserved. For a uniform feasible team the expected distance is $m$, including when the initial team is not built out of complementary pairs.

\lead{Example.}
At $m=8$ the outer reference admits 412 outcomes with two replacements and the alternating reference 480. The former uses just fifteen possible totals at this distance. Its nonzero centered deviations are the even integers from two through fourteen. The alternating reference uses 39 totals, with largest absolute deviation 54. Dividing the counts by the number of totals would give only average multiplicity. For example the central total alone gives $8^2=64$ outcomes for each choice.

\section{Comparison and reproducibility}
The upper panel on each page counts outcomes. The second reports the number of possible transferred sums and maximum absolute centered deviation, with a dash for empty support. Reflect all rows except the middle one to recover the full distribution. The total variation distance is
\[
 \frac{\sum_{r=0}^{2m}|F_{A_E}(r)-F_{A_O}(r)|}
 {2\sum_{r=0}^{2m} F_{A_O}(r)}.
\]
It decreases across the displayed examples. Neither monotonicity for all $m$ nor convergence at any particular rate follows from these computations.

The Python program enumerates feasible teams independently through $m=4$, checks reflection and the outer pair formula, and compares totals across references. Lean 4.19.0 checked cancellation of the retained weight, the distance reflection arithmetic and an inner versus outer size inequality twice. The count formulas and asymptotics are written proofs. OpenAI Codex generated the paper and checks under the direction of contributor Jaden Wong. No human review is claimed.

\clearpage\subsection*{Teams of size 16}
Weights run from one through 32. Each team must weigh 264. The final column subtracts the outer reference count from the alternating reference count.
\begin{center}\renewcommand{\arraystretch}{0.89}\footnotesize\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrr}\toprule
exchanges&outer&alternating&difference\\\midrule
0&1&1&0\\
1&0&0&0\\
2&412&480&68\\
3&4548&3796&-752\\
4&61736&68304&6568\\
5&272828&247708&-25120\\
6&1025914&1097216&71302\\
7&1817046&1689730&-127316\\
8&2543576&2694076&150500\\
\bottomrule\end{tabular}\end{center}
\noindent Common sums and largest absolute centered deviations
\begin{center}\renewcommand{\arraystretch}{0.89}\footnotesize\begin{tabular}{rrrrr}\toprule $r$&outer sums&outer max&alternate sums&alternate max\\\midrule
0&1&0&1&0\\
1&0&--&0&--\\
2&15&14&39&54\\
3&36&39&56&55\\
4&49&48&85&92\\
5&56&55&96&97\\
6&61&60&111&114\\
7&64&63&118&119\\
8&65&64&115&118\\
\bottomrule\end{tabular}\end{center}
\lead{Mass moved.} After reflection both count columns sum to 8908546. Their positive differences sum to 306376, giving a total variation distance of approximately $0.0343912$ between the exchange laws.
\clearpage\subsection*{Teams of size 18}
Weights run from one through 36. Each team must weigh 333. The final column subtracts the outer reference count from the alternating reference count.
\begin{center}\renewcommand{\arraystretch}{0.89}\footnotesize\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrr}\toprule
exchanges&outer&alternating&difference\\\midrule
0&1&1&0\\
1&0&0&0\\
2&589&689&100\\
3&8588&7220&-1368\\
4&151240&167268&16028\\
5&923660&846852&-76808\\
6&4705750&5009074&303324\\
7&12207262&11502812&-704450\\
8&24525494&25708682&1183188\\
9&28047854&26607826&-1440028\\
\bottomrule\end{tabular}\end{center}
\noindent Common sums and largest absolute centered deviations
\begin{center}\renewcommand{\arraystretch}{0.89}\footnotesize\begin{tabular}{rrrrr}\toprule $r$&outer sums&outer max&alternate sums&alternate max\\\midrule
0&1&0&1&0\\
1&0&--&0&--\\
2&17&16&45&62\\
3&42&45&64&63\\
4&57&56&99&108\\
5&66&65&112&113\\
6&73&72&133&138\\
7&78&77&144&147\\
8&81&80&151&152\\
9&82&81&150&153\\
\bottomrule\end{tabular}\end{center}
\lead{Mass moved.} After reflection both count columns sum to 113093022. Their positive differences sum to 3005280, giving a total variation distance of approximately $0.0265735$ between the exchange laws.
\clearpage\subsection*{Teams of size 20}
Weights run from one through 40. Each team must weigh 410. The final column subtracts the outer reference count from the alternating reference count.
\begin{center}\renewcommand{\arraystretch}{0.89}\footnotesize\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrr}\toprule
exchanges&outer&alternating&difference\\\midrule
0&1&1&0\\
1&0&0&0\\
2&810&950&140\\
3&15084&12752&-2332\\
4&334687&370091&35404\\
5&2698382&2492092&-206290\\
6&17919940&19011648&1091708\\
7&63921650&60783078&-3138572\\
8&174981388&182204288&7222900\\
9&291499446&279902296&-11597150\\
10&367854566&381042950&13188384\\
\bottomrule\end{tabular}\end{center}
\noindent Common sums and largest absolute centered deviations
\begin{center}\renewcommand{\arraystretch}{0.89}\footnotesize\begin{tabular}{rrrrr}\toprule $r$&outer sums&outer max&alternate sums&alternate max\\\midrule
0&1&0&1&0\\
1&0&--&0&--\\
2&19&18&51&70\\
3&48&51&72&71\\
4&65&64&113&124\\
5&76&75&128&129\\
6&85&84&155&162\\
7&92&91&168&171\\
8&97&96&181&184\\
9&100&99&188&189\\
10&101&100&187&190\\
\bottomrule\end{tabular}\end{center}
\lead{Mass moved.} After reflection both count columns sum to 1470597342. Their positive differences sum to 29888688, giving a total variation distance of approximately $0.0203242$ between the exchange laws.
\clearpage\subsection*{Teams of size 22}
Weights run from one through 44. Each team must weigh 495. The final column subtracts the outer reference count from the alternating reference count.
\begin{center}\renewcommand{\arraystretch}{0.89}\footnotesize\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrr}\toprule
exchanges&outer&alternating&difference\\\midrule
0&1&1&0\\
1&0&0&0\\
2&1081&1271&190\\
3&25018&21246&-3772\\
4&683027&755163&72136\\
5&7024724&6524440&-500284\\
6&59002239&62445599&3443360\\
7&276706144&264874686&-11831458\\
8&991864464&1028181802&36317338\\
9&2262417482&2189987438&-72430044\\
10&3906440622&4016928426&110487804\\
11&4490898224&4359787684&-131110540\\
\bottomrule\end{tabular}\end{center}
\noindent Common sums and largest absolute centered deviations
\begin{center}\renewcommand{\arraystretch}{0.89}\footnotesize\begin{tabular}{rrrrr}\toprule $r$&outer sums&outer max&alternate sums&alternate max\\\midrule
0&1&0&1&0\\
1&0&--&0&--\\
2&21&20&57&78\\
3&54&57&80&79\\
4&73&72&127&140\\
5&86&85&144&145\\
6&97&96&177&186\\
7&106&105&192&195\\
8&113&112&211&216\\
9&118&117&222&225\\
10&121&120&229&230\\
11&122&121&228&231\\
\bottomrule\end{tabular}\end{center}
\lead{Mass moved.} After reflection both count columns sum to 19499227828. Their positive differences sum to 300641656, giving a total variation distance of approximately $0.0154181$ between the exchange laws.
\clearpage\subsection*{Teams of size 24}
Weights run from one through 48. Each team must weigh 588. The final column subtracts the outer reference count from the alternating reference count.
\begin{center}\renewcommand{\arraystretch}{0.89}\footnotesize\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrr}\toprule
exchanges&outer&alternating&difference\\\midrule
0&1&1&0\\
1&0&0&0\\
2&1406&1656&250\\
3&39600&33752&-5848\\
4&1304908&1442608&137700\\
5&16668792&15551710&-1117082\\
6&172840788&182595514&9754726\\
7&1030493138&991448694&-39044444\\
8&4688964419&4845423135&156458716\\
9&14014691032&13643888822&-370802210\\
10&31789090232&32534096074&745005842\\
11&49887596806&48772154640&-1115442166\\
12&59551601776&60781710808&1230109032\\
\bottomrule\end{tabular}\end{center}
\noindent Common sums and largest absolute centered deviations
\begin{center}\renewcommand{\arraystretch}{0.89}\footnotesize\begin{tabular}{rrrrr}\toprule $r$&outer sums&outer max&alternate sums&alternate max\\\midrule
0&1&0&1&0\\
1&0&--&0&--\\
2&23&22&63&86\\
3&60&63&88&87\\
4&81&80&141&156\\
5&96&95&160&161\\
6&109&108&199&210\\
7&120&119&216&219\\
8&129&128&241&248\\
9&136&135&256&261\\
10&141&140&267&270\\
11&144&143&274&275\\
12&145&144&273&276\\
\bottomrule\end{tabular}\end{center}
\lead{Mass moved.} After reflection both count columns sum to 262754984020. Their positive differences sum to 3052823500, giving a total variation distance of approximately $0.0116185$ between the exchange laws.
\clearpage\subsection*{Teams of size 26}
Weights run from one through 52. Each team must weigh 689. The final column subtracts the outer reference count from the alternating reference count.
\begin{center}\renewcommand{\arraystretch}{0.89}\footnotesize\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrr}\toprule
exchanges&outer&alternating&difference\\\midrule
0&1&1&0\\
1&0&0&0\\
2&1791&2113&322\\
3&60298&51552&-8746\\
4&2360002&2608866&248864\\
5&36651118&34321314&-2329804\\
6&459996506&485277422&25280916\\
7&3396628128&3281038018&-115590110\\
8&19137697809&19731485165&593787356\\
9&72524265920&70907257314&-1617008606\\
10&209343902485&213573322309&4229419824\\
11&429510721310&421933810770&-7576910540\\
12&674989684132&685765599226&10775915094\\
13&770289821726&757664212586&-12625609140\\
\bottomrule\end{tabular}\end{center}
\noindent Common sums and largest absolute centered deviations
\begin{center}\renewcommand{\arraystretch}{0.89}\footnotesize\begin{tabular}{rrrrr}\toprule $r$&outer sums&outer max&alternate sums&alternate max\\\midrule
0&1&0&1&0\\
1&0&--&0&--\\
2&25&24&69&94\\
3&66&69&96&95\\
4&89&88&155&172\\
5&106&105&176&177\\
6&121&120&221&234\\
7&134&133&240&243\\
8&145&144&271&280\\
9&154&153&288&293\\
10&161&160&305&310\\
11&166&165&316&319\\
12&169&168&323&324\\
13&170&169&322&325\\
\bottomrule\end{tabular}\end{center}
\lead{Mass moved.} After reflection both count columns sum to 3589093760726. Their positive differences sum to 31249304752, giving a total variation distance of approximately $0.0087067$ between the exchange laws.
\clearpage\subsection*{Teams of size 28}
Weights run from one through 56. Each team must weigh 798. The final column subtracts the outer reference count from the alternating reference count.
\begin{center}\renewcommand{\arraystretch}{0.89}\footnotesize\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrr}\toprule
exchanges&outer&alternating&difference\\\midrule
0&1&1&0\\
1&0&0&0\\
2&2240&2646&406\\
3&88856&76164&-12692\\
4&4075279&4504863&429584\\
5&75609292&71021118&-4588174\\
6&1129889548&1190670670&60781122\\
7&10118780074&9806141020&-312639054\\
8&69179846479&71206320095&2026473616\\
9&323984709784&317808106034&-6176603750\\
10&1160294936890&1181149903006&20854966116\\
11&3013084400696&2970269982948&-42814417748\\
12&6035503014425&6113731056223&78228041798\\
13&8991225282972&8879488102974&-111737179998\\
14&10387591861412&10507341358960&119749497548\\
\bottomrule\end{tabular}\end{center}
\noindent Common sums and largest absolute centered deviations
\begin{center}\renewcommand{\arraystretch}{0.89}\footnotesize\begin{tabular}{rrrrr}\toprule $r$&outer sums&outer max&alternate sums&alternate max\\\midrule
0&1&0&1&0\\
1&0&--&0&--\\
2&27&26&75&102\\
3&72&75&104&103\\
4&97&96&169&188\\
5&116&115&192&193\\
6&133&132&243&258\\
7&148&147&264&267\\
8&161&160&301&312\\
9&172&171&320&325\\
10&181&180&343&350\\
11&188&187&358&363\\
12&193&192&369&372\\
13&196&195&376&377\\
14&197&196&375&378\\
\bottomrule\end{tabular}\end{center}
\lead{Mass moved.} After reflection both count columns sum to 49596793134484. Their positive differences sum to 322090882832, giving a total variation distance of approximately $0.0064942$ between the exchange laws.
\clearpage\subsection*{Teams of size 30}
Weights run from one through 60. Each team must weigh 915. The final column subtracts the outer reference count from the alternating reference count.
\begin{center}\renewcommand{\arraystretch}{0.89}\footnotesize\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrr}\toprule
exchanges&outer&alternating&difference\\\midrule
0&1&1&0\\
1&0&0&0\\
2&2759&3263&504\\
3&127330&109386&-17944\\
4&6764283&7477109&712826\\
5&147752732&139148432&-8604300\\
6&2592831563&2729885551&137053988\\
7&27682718354&26899305668&-783412686\\
8&225822211019&232139978375&6317767356\\
9&1280360067414&1259256117738&-21103949676\\
10&5572823289983&5664181267339&91357977356\\
11&17859757063472&17652425548372&-207331515100\\
12&44440052471655&44927820480707&487768009052\\
13&83700783810858&82894091656304&-806692154554\\
14&123382757811115&124467109499409&1084351688294\\
15&139274714324206&138006687213974&-1268027110232\\
\bottomrule\end{tabular}\end{center}
\noindent Common sums and largest absolute centered deviations
\begin{center}\renewcommand{\arraystretch}{0.89}\footnotesize\begin{tabular}{rrrrr}\toprule $r$&outer sums&outer max&alternate sums&alternate max\\\midrule
0&1&0&1&0\\
1&0&--&0&--\\
2&29&28&81&110\\
3&78&81&112&111\\
4&105&104&183&204\\
5&126&125&208&209\\
6&145&144&265&282\\
7&162&161&288&291\\
8&177&176&331&344\\
9&190&189&352&357\\
10&201&200&381&390\\
11&210&209&400&407\\
12&217&216&415&420\\
13&222&221&426&429\\
14&225&224&433&434\\
15&226&225&432&435\\
\bottomrule\end{tabular}\end{center}
\lead{Mass moved.} After reflection both count columns sum to 692260288169282. Their positive differences sum to 3339866418752, giving a total variation distance of approximately $0.0048246$ between the exchange laws.

\end{document}